\documentclass[11pt, english]{article}

\usepackage[margin= 1.9 cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{setspace}
\usepackage{mathtools}
\usepackage{verbatim}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{graphicx}
\usepackage[title]{appendix}
\usepackage[inline]{enumitem}
\usepackage{framed}
\usepackage{subcaption}
\usepackage{microtype,xurl}
\usepackage{caption}
\usepackage{listings}
\usepackage{xcolor}

\newcommand{\myfloatalign}{\centering}
\usepackage{floatrow}
\usepackage[T1]{fontenc}

\lstdefinestyle{verifier}{
  language=Python,
  basicstyle=\ttfamily\fontsize{8.1}{10.2}\selectfont,
  keywordstyle=\bfseries,
  commentstyle=\itshape,
  stringstyle=\ttfamily,
  showstringspaces=false,
  keepspaces=true,
  columns=fullflexible,
  breaklines=true,
  breakatwhitespace=false,
  numbers=left,
  numberstyle=\tiny,
  numbersep=7pt,
  xleftmargin=1.6em,
  aboveskip=0.8em,
  belowskip=0.8em,
  tabsize=4,
  upquote=true
}

\theoremstyle{plain}

\newtheorem*{thm*}{Theorem}
\newtheorem{thm}{Theorem}

\newtheorem*{lem*}{Lemma}
\newtheorem{lem}[thm]{Lemma}

\newtheorem*{claim*}{Claim}
\newtheorem{claim}{Claim}

\newtheorem{cor}[thm]{Corollary}

\newtheorem{qn}{Question}

\theoremstyle{definition}

\newtheorem*{defn*}{Definition}

\theoremstyle{remark}

\makeatletter
\newenvironment{claimproof}[1][Proof]{\par
	\pushQED{\qed}%
	
	\normalfont \topsep6\p@\@plus6\p@\relax
	\trivlist
	\item[\hskip\labelsep
	\textit{#1}\@addpunct{.}~]\ignorespaces
}{%
	\popQED\endtrivlist\@endpefalse
}
\makeatother

\expandafter\def\expandafter\normalsize\expandafter{%
    \normalsize
    \setlength\abovedisplayskip{8pt}
    \setlength\belowdisplayskip{8pt}
    \setlength\abovedisplayshortskip{4pt}
    \setlength\belowdisplayshortskip{4pt}
}

\usepackage[square,sort,comma,numbers]{natbib}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\setlist[itemize]{leftmargin=*}

\theoremstyle{plain}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\newcommand{\dichi}{\vec{\chi}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cD}{\mathcal D}

\newcommand{\ovl}{\overline}

\hypersetup{pdftitle={Triangle-free k-chromatic graphs with dichromatic number two},
            pdfauthor={Fankang He, Zijian Ren}}
\title{Triangle-free $k$-chromatic graphs with dichromatic number two}
\author{Fankang He%
    \thanks{Faculty of Mathematics, University of Vienna, Vienna, Austria. Email: 
        \href{mailto:fankang.he@univie.ac.at}{\ttfamily fankang.he@univie.ac.at}.}
    \and Zijian Ren%
        \thanks{School of Mathematical Sciences and LPMC, Nankai University. Email: 
        \href{mailto:renzijian@mail.nankai.edu.cn}{\ttfamily renzijian@mail.nankai.edu.cn}. Supported by the Fundamental Research Funds for the Central Universities, Nankai University(63263083)} 
  }
\date{}

\begin{document}
\maketitle
\begin{abstract}
    The \emph{dichromatic number} of a graph $G$ is the least integer $k$ such that every orientation of $G$ admits a vertex coloring with $k$ colors in which no directed cycle is monochromatic. 
    In the late 1970s, Erd\H{o}s and Neumann-Lara asked whether large chromatic number forces large dichromatic number.  
    We answer this question in the negative by constructing triangle-free graphs with arbitrarily large chromatic number and dichromatic number two. 
\end{abstract}

\section{Introduction}\label{sec:introduction}

The \emph{chromatic number} of a graph $G$, denoted by $\chi(G)$, is the minimum number $k$ such that $V(G)$ can be partitioned into $k$ independent sets.
The \emph{dichromatic number} of a digraph $D$, denoted by $\vec{\chi}(D)$, is the minimum number $k$ such that $V(D)$ can be partitioned into $k$ acyclic sets. 
Here a set is acyclic if the digraph it induces contains no directed cycle. 
The \emph{dichromatic number} of a graph $G$, denoted by $\vec{\chi}(G)$, is the maximum dichromatic number over all its orientations.

In the late 1970s, Erd\H{o}s and Neumann-Lara posed the following question. 

\begin{qn}[\cite{Erdos1980problems}]\label{ques:chi_dichi}
    For every positive integer $k$, does there exist an integer $f_k$ such that every graph $G$ with $\chi(G)\ge f_k$ satisfies $\vec{\chi}(G)\ge k$?
\end{qn} 

Clearly we can take $f_1=1$ and $f_2=3$. Indeed, a graph of chromatic number at least three contains an odd cycle, which we can orient cyclically. 
For all $k \geq 3$, we give a negative answer in the strongest possible sense.

\begin{samepage}
\begin{thm}\label{thm:main}
    For every integer $r\ge 2$, there is a finite triangle-free graph $H$ such that
    \[
        \chi(H)=r+1\qquad\text{and}\qquad \dichi(H)=2.
    \]
    Moreover, every proper subgraph of $H$ is $r$-colorable, and both the minimum degree and the degeneracy of $H$ are equal to $r$.
\end{thm}
\end{samepage}


\textbf{Previous work.}
Mohar and Wu~\cite[Theorem~1.3]{Mohar2016dichromatic} answered the fractional analogue of Question~\ref{ques:chi_dichi} in the affirmative. In particular, $\chi_f(G)$ is bounded in terms of $\dichi(G)$. 
Here $\chi_f(G)$ denotes the \emph{fractional chromatic number} of $G$, the least $t>0$ for which there exists a random independent set containing each vertex with probability at least $1/t$. 
Thus, to answer Question~\ref{ques:chi_dichi} in the negative, we need graphs with arbitrarily large chromatic number and bounded fractional chromatic number.

Kneser graphs provide classical examples of such graphs. The vertices of $KG(n,r)$ are the $r$-subsets of $[n]=\{1,\ldots,n\}$, with disjoint sets adjacent. The family of all $r$-subsets containing a uniformly random element of $[n]$ shows that $\chi_f(KG(n,r))\le n/r$, whereas $\chi(KG(n,r))=n-2r+2$ for $n\ge 2r$ by Lov\'asz~\cite[Theorem~$1'$]{Lovasz}. However, Mohar and Wu~\cite[Theorem~3.5]{Mohar2016dichromatic} showed that Question~\ref{ques:chi_dichi} has an affirmative answer for Kneser graphs. Harutyunyan and Puig i Surroca~\cite[Theorem~6]{HP} subsequently obtained a lower bound linear in $\chi(KG(n,r))$ for $2\le r\le n/2$ and sufficiently large $n$.

For an $n$-vertex graph $G$, Aboulker, Havet, Pirot and Schabanel~\cite[Theorem~11]{AHPS} proved that $\chi(G)=O(\dichi(G)\log n)$. For $\dichi(G)=2$, the online note~\cite{Davisbound} gives the stronger bound $\chi(G)=O(\log n/\log\log n)$. Thus any graph $H$ as in Theorem~\ref{thm:main} has at least $r^{\Omega(r)}$ vertices. Although $H$ is $r$-degenerate, it must have a vertex of degree at least $2^{\Omega(r)}$. Indeed, for every graph $G$ of maximum degree $\Delta\ge1$, the online note~\cite{DavisENL} gives $\chi(G)\le\dichi(G)\lceil 2\log_2\Delta+10\rceil$.

Puig i Surroca~\cite[Theorem~2.4]{Puig} showed that if every independent set in $G$ has size $o(n)$, then $G$ admits an orientation in which every acyclic set has size $o(n)$.

The list analogue of Question~\ref{ques:chi_dichi}, in which each vertex must receive a color from its own prescribed list, also has an affirmative answer, as shown by Harutyunyan, Picasarri-Arrieta and Puig i Surroca~\cite[Theorem~3 and Corollary~4]{HPP}. Since $H$ has minimum degree $r$, their result guarantees an orientation of $H$ with list dichromatic number $\Omega(\log r)$.

One natural approach to Question~\ref{ques:chi_dichi} is to seek an orientation of $G$ in which every acyclic set induces a subgraph of small chromatic number. Indeed, if every such subgraph has chromatic number at most $t$, then $\chi(G)\le t\dichi(G)$. However, the construction in~\cite{Davis} shows that even a strict decrease in chromatic number cannot be guaranteed. For every integer $s\ge 3$, it yields graphs $G$ of chromatic number $s$, degeneracy $s-1$, and arbitrarily large girth such that every orientation of $G$ admits an acyclic set $W$ with $\chi(G[W])=s$.

\medskip
\textbf{Organization of the paper.}
In Section~\ref{sec:proof-ideas} we outline the proof and state Lemma~\ref{lem:step}, which describes one step of our construction.
In Section~\ref{sec:main} we deduce Theorem~\ref{thm:main} from this lemma.
In Section~\ref{sec:incidence} we reduce the proof of Lemma~\ref{lem:step} to Lemma~\ref{lem:star}, which concerns the selection of stars whose union is acyclic.
In Section~\ref{sec:rounds} we prove a weaker version of Lemma~\ref{lem:star} in which the selection may depend on earlier orientations.
The proof uses Lemma~\ref{lem:select}, a lemma on selecting vertices while preserving several linear orders, which we prove in Section~\ref{sec:rows}.
In Section~\ref{sec:independent} we establish a prediction lemma (Lemma~\ref{lem:prediction}) and use it to complete the proof of Lemma~\ref{lem:star}.
In Section~\ref{sec:remarks} we relate our construction to Zykov's and answer a question of Erd\H{o}s and Gimbel in the negative.
Appendix~\ref{sec:tucker} gives a short proof of the octahedral form of Tucker's lemma, which we use to establish Lemma~\ref{lem:signs}. 

\section{Proof ideas}\label{sec:proof-ideas}

We start with Zykov's construction~\cite[proof of Theorem~8, pp.~178--179]{Zykov}. Let $K$ be a graph with $\chi(K)=r$. Take $r$ disjoint copies of $K$ and for each choice of one vertex from each copy add a new vertex adjacent to precisely these $r$ vertices. We call the new vertices \emph{centers}. In any proper $r$-coloring of the copies we may choose a vertex of color $i$ in the $i$-th copy for each $i\in[r]$. No color is left for the corresponding center. Conversely, one new color suffices for all centers.

Now orient the graph and suppose that each copy has an acyclic two-coloring in the sense of Neumann-Lara~\cite{NeumannLara}. If all but at most one neighbor of a center have the same color, give the center the other color. A monochromatic directed cycle through the center would have to use two neighbors of its color. For $r=3$ this always works. Starting with a five-cycle gives a triangle-free $4$-chromatic graph of dichromatic number two.

What goes wrong when $r=4$? Orient a cycle cyclically in each copy. Both colors must occur in every acyclic two-coloring of each copy. Thus some center has two neighbors of each color, and at this center neither choice gives the preceding guarantee.

In fact, we cannot keep all the stars at every step. If $\chi_f(K)=t$, the formula of Charbit and Sereni~\cite[Theorem~1]{CS} for the Zykov product of $r$ copies of $K$ gives fractional chromatic number at least $t+1-t(1-1/t)^r$. If $t$ stayed bounded as we iterated the construction, we would gain at least $1/2$ at each sufficiently large step, a contradiction. Thus Mohar and Wu's theorem forces the dichromatic numbers to grow.

We will choose the stars more carefully. For each orientation we \emph{mark} some centers, allowing these centers to have many neighbors of their own color. Replace each copy by a point and keep only the edges to marked centers. If the resulting digraph is acyclic, we can color the marked centers arbitrarily, provided each unmarked center has at most one neighbor of its color. Indeed, any monochromatic directed cycle meeting a center would give a directed closed walk in this digraph.

The construction in~\cite{Davis} also joins new vertices to
distinct copies and uses an ordering of the copies. In our
setting, the additional difficulty is to partition \emph{all}
the vertices into two acyclic sets. This requires us to
control the unmarked centers as well.

\medskip
\textbf{Forcing a new color.}
Call the colors in a proper coloring \emph{labels} and the two acyclic colors \emph{bits}. Several acyclic two-colorings give each vertex a binary word, one bit per coloring. Let $L(T)$ be the set of labels on vertices with word $T$.

For a moment suppose we could choose the neighbors of a center after seeing the labels and the words. If $L(T)=L(U)$, join the center to one vertex of each label in $L(T)$, all with word $T$.

The center needs a label outside $L(U)$, so giving it word $U$ would increase $|L(U)|$. This is particularly convenient if $U$ is the bitwise complement $\ovl T$ of $T$, since then every edge at the center joins opposite bits in every coordinate.

With $r$ labels, $T\mapsto L(T)$ colors the words with at most $2^r$ colors. Can we find two complementary words of the same color? Even two colors suffice to separate every word from its complement, by coloring according to the first bit. However, in any $c$-coloring of binary words of a given length, two words of the same color agree in fewer than $c$ positions (see Lemma~\ref{lem:signs} below). We allow the two words to coincide.

For such a pair $T,U$, giving the center word $\ovl T$ makes only a few errors relative to $U$. Can we use several such centers as neighbors at the next step? We can if their error sets are disjoint, since at each coordinate at most one neighbor then has the wrong bit. This suggests looking for distinct labels for a list of disjoint sets of allowed errors.

Suppose we can fill such a list with distinct labels, but cannot append an entry whose available labels form a set $L$. Then \emph{every} filling of the original list uses \emph{every} label in $L$, since any unused label would extend it. We seek two such failures with the same $L$ for nearly complementary words $T,U$. The first will force all labels in $L$ onto the neighbors of a center. The second will put the center's own label in $L$.

There are two difficulties. We must choose the neighbors before seeing the labels, and the word at a fixed vertex may change with the orientation.

\subsection{One step of the construction}\label{sec:step}

Fix $r\ge 2$ as in Theorem~\ref{thm:main}. All graphs are finite and simple, and all sets used in the construction are finite. We fix orders to break ties. Write $[n]=\{1,\ldots,n\}$ and $[0]=\varnothing$. A \emph{labeling} of $K$ is a map $\lambda:V(K)\to[r]$. Our aim is to construct a graph in which every labeling gives a monochromatic edge.

Write $\mathcal O(K)$ for the set of orientations of $K$. A graph $K$ with \emph{coordinates} $X\ne\varnothing$ comes with a word $z_v(O):X\to\{0,1\}$ for every vertex $v$ and every orientation $O$ of $K$. For each $x\in X$, the coloring $v\mapsto z_v(O)(x)$ must be acyclic in $O$.

A center at one step may be a neighbor at the next. We need to know how accurately it reads $U$ as the orientation varies. At an unmarked center we use the safe word $\ovl T$, whereas at a marked center we can write $U$ itself. We will be able to prescribe a small set $F$ of orientations, called \emph{tests}, and find a center marked on all of them. This suggests two sets of allowed errors. Those in $A$ are always allowed, those in the \emph{reserve} $P$ only outside the tests.

\begin{defn*}
    Given a labeling of $K$, a set $F\subseteq\mathcal O(K)$ of tests, a word $T$ on $X$ and disjoint $A,P\subseteq X$, let $\cL_F(T;A,P)$ be the set of labels $\lambda(v)$ of vertices $v$ satisfying
    \begin{align*}
        z_v(O)(x)&=T(x) &&\text{for all $O$ and all $x\notin A\cup P$,}\\
        z_v(O)(x)&=T(x) &&\text{for all $O\in F$ and all $x\notin A$.}
    \end{align*}
    A list $A_1,\ldots,A_d$ of pairwise disjoint sets outside the reserve $P$ can be \emph{filled} for $T,P$ if there are distinct labels $a_j\in\cL_F(T;A_j,P)$ for $j\in[d]$.
\end{defn*}

The same vertex must work for every $O$. We allow empty lists and repeated empty entries. Even an empty entry needs its own label.

To pass from $K$ with coordinates $X\times Y$ to $H$ with coordinates $X$, we take a \emph{slice} in each copy of $K$ in $H$. For $O\in\mathcal O(H)$ we put
\[
    z^H_v(O)(x)=z^K_v(O|_K)(x,y)
\]
with a single $y\in Y$ for all $v$ in this copy and all $x\in X$. The choice of $y$ may depend on the copy and on $O$. We lift words and sets from $X$ to $X\times Y$ by ignoring the last coordinate. In particular, we identify $A$ with $A\times Y$.

For a vertex witnessing a label in $\cL_{F'}(T;A,P\times D)$, an error over $P$ requires both $y\in D$ and $O|_K\notin F'$ (see Figure~\ref{fig:slices}). Thus any slice outside $D$ avoids these errors. The difficulty is that several centers may need different vertices in the same copy, where we have only one slice to choose.

\begin{figure}[!ht]
    \myfloatalign
    \begin{tikzpicture}[x=.65cm,y=.4cm,font=\small]
        \foreach \x/\test/\slice in {0/0/3,10/1/4}{
            \begin{scope}[shift={(\x,0)}]
                \fill[black!24] (0,3) rectangle (5,4);
                \ifnum\test=0
                    \fill[black!24] (1,1) rectangle (2,3);
                    \fill[black!24] (3,1) rectangle (4,3);
                \fi
                \foreach \i in {0,...,5}{
                    \draw[thin] (\i,0)--(\i,5);
                    \draw[thin] (0,\i)--(5,\i);
                }
                \foreach \i in {1,...,5}{
                    \node at (\i-.5,5.62) {$\i$};
                    \node at (-.43,5.5-\i) {$\i$};
                }
                \node at (-.55,5.62) {$x\backslash y$};
                \draw[very thick] (\slice-1,0) rectangle (\slice,5);
                \ifnum\test=0
                    \node at (2.5,-.88) {$O|_K\notin F'$};
                \else
                    \node at (2.5,-.88) {$O|_K\in F'$};
                \fi
            \end{scope}
        }
    \end{tikzpicture}
    \caption{Possible errors in $\cL_{F'}(T;A,P\times D)$ for $A=\{2\}$, $P=\{3,4\}$ and $D=\{2,4\}$ are shaded. In both indicated slices only the second bit may be wrong.}
    \label{fig:slices}
\end{figure}

\begin{lem}\label{lem:step}
    Given a nonempty set $X$ and an integer $q\ge 1$, there exist a nonempty set $Y$ and an integer $q'\ge q$ with the following property.

    From any graph $K$ with coordinates $X\times Y$ we can construct a graph $H$ with coordinates $X$ by taking one or more disjoint copies of $K$ and adding an independent set of centers. Each copy uses a slice of its words. Each center has at most $r$ neighbors, all in different copies.

    For any labeling of $H$ and any set $F$ of at most $q$ tests we can choose a copy of $K$ and a set $F'$ of at most $q'$ tests on it, including all restrictions of $F$, such that the following holds.

    Let $0\le d\le r$ and let $a_1,\ldots,a_d$ be distinct elements of $[r]$. Let $T,U$ be words on $X$, let $A_1,\ldots,A_d,P$ be pairwise disjoint subsets of $X$ and let $D\subseteq Y$ have size at most $2q$. If in the chosen copy
    \begin{equation}\label{eq:hyp}
        a_j\in\cL_{F'}(T;A_j,P\times D),\qquad j\in[d],
    \end{equation}
    then some center $v$ of $H$ has exactly $d$ neighbors with labels $a_1,\ldots,a_d$ and satisfies
    \begin{equation}\label{eq:center}
        z_v(O)=U\quad\text{for }O\in F,\qquad
        z_v(O)\in\{U,\ovl T\}\quad\text{for every }O\in\mathcal O(H).
    \end{equation}
\end{lem}

The same copy works for every choice of words, sets and labels. It tells us which labels we can ask for, although the actual neighbors may all come from other copies. Also, $Y,q'$ are chosen before $K$, so we can choose all coordinate sets before constructing any graphs.


\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

As we pass to a copy in Lemma~\ref{lem:step}, each coordinate branches into many new ones. To compare two failures we will need to change one of the words wherever the two agree. We leave a few coordinates undecided at each level, so that every agreement lies below a coordinate undecided one level earlier.

\subsection{Nearly complementary words}\label{sec:tree}

Write $u\preceq v$ if $v$ is obtained from a string $u$ of signs and blanks by filling zero or more of its blanks. Write $-u$ for the string obtained by reversing every sign and keeping the blanks. We count sign changes after erasing all blanks.

\begin{lem}\label{lem:signs}
    Let $c\ge 1$. Color the strings of length $n$ with fewer than $c$ blanks and fewer than $c$ sign changes using $c$ colors. There exist $u\preceq v$ such that $u$ and $-v$ have the same color.
\end{lem}

\begin{proof}
    For $n<c$ take both strings entirely blank, and for $c=1$ take both strings entirely positive. Suppose $n\ge c\ge 2$ and write $b(w)\in[c]$ for the color of $w$.

    We use Tucker's lemma~\cite{Tucker} in its octahedral form~\cite[Lemma~4.1]{Ziegler}. If every string $w$ containing at least one sign receives a label in $\{\pm1,\ldots,\pm(n-1)\}$ and opposite strings receive opposite labels, two comparable strings receive opposite labels. For completeness we give a short proof in Appendix~\ref{sec:tucker}.

    Following P\'alv\"olgyi~\cite[Definition~2.1 and proof of Theorem~2.2]{Palvolgyi}, let $M(w)$ be the largest number of sign changes in a completion of $w$. All maximizing completions start with the same sign, since they must alternate up to the first prescribed sign. For $M(w)\ge c$ give $w$ the label $M(w)$ with this initial sign.

    If $M(w)<c$, the color $b(w)$ is defined. Indeed, completing a string cannot decrease its number of sign changes. Also, we can make at least one change per blank by filling the initial blanks alternately backwards from the first sign and then filling each remaining blank opposite to its predecessor. If $b(w)=b(-w)$ we are done. Otherwise give $w$ the label of absolute value $\min\{b(w),b(-w)\}$, positive if $b(w)<b(-w)$ and negative otherwise.

    The labels in the second case have absolute value at most $c-1$. Both rules change the sign of the label on negating the string. Take comparable strings $u\preceq v$ with opposite labels. If $M(u)=M(v)\ge c$, any maximizing completion of $v$ also maximizes the number of changes for $u$, so their initial signs agree. Thus both labels come from the second rule. Negating both strings if necessary, let $u$ have the positive label. Its value is $b(u)$ and the opposite label is $-b(-v)$, as desired.
\end{proof}

In particular, in any $c$-coloring of the binary words of length $n$, two words of the same color, possibly equal, agree in fewer than $c$ positions. Indeed, identify signs with bits and color a string by the color of the word obtained by filling all blanks with zeros. The two words given by Lemma~\ref{lem:signs} can agree only at blanks of $u$.

\medskip
\textbf{Words on a tree.}
Let $X_0,\ldots,X_N$ be the levels of a rooted tree with all leaves at level $N$. Identify a set on one level with its descendants on any later level, and lift words in the same way. Consider assignments of $0,1,\text{?}$ to the vertices in which the root receives a question mark, every definite bit is inherited by all descendants, and every level has fewer than $c$ question marks, where $c\ge2$. Write $C_i(x)$ for the set of question marks of an assignment $x$ on $X_i$.

\begin{lem}\label{lem:tree}
    In any $c$-coloring of these assignments there are two, possibly equal, assignments $x,y$ of the same color such that for every $1\le i\le N$,
    \[
        C_i(y)\subseteq C_i(x)\subseteq C_{i-1}(y)
        \qquad\text{and}\qquad
        x,y\text{ have opposite bits on }X_i\setminus C_i(x).
    \]
\end{lem}

\begin{proof}
    Order the leaves so that the descendants of each vertex are consecutive. Replace each leaf by a block of $(2N+1)c$ positions. Each vertex now corresponds to an interval.

    Given a string as in Lemma~\ref{lem:signs} on these positions, put a question mark at the root. At level $i\ge 1$ put a question mark if the interval contains at least $ic$ occurrences of each sign, and write the majority bit otherwise. Each interval contains more than $2Nc$ signs, so this majority is unique. A definite bit is inherited since the number of minority signs can only decrease while the threshold increases. Each question mark at a positive level requires a sign change inside its interval, so there are fewer than $c$ of them on each level.

    Color the string by the color of its assignment. Take $u\preceq v$ from Lemma~\ref{lem:signs} and let $x,y$ be the assignments for $-v,u$, respectively. Filling blanks preserves every question mark, giving $C_i(y)\subseteq C_i(x)$. If an interval contains at least $ic$ of each sign in $v$, it already contained more than $(i-1)c$ of each in $u$, since we filled fewer than $c$ blanks. Its parent therefore has a question mark in $y$. Finally, wherever $x$ is definite the minority sign in $v$ occurs fewer than $ic$ times, hence so does that sign in $u$. Negating $v$ gives the opposite bits as required.
\end{proof}

\subsection{The construction}\label{sec:copies}

We try to extend a list in $B=2^r+1$ ways, so if all attempts fail, two give the same set of available labels. Each time we divide an interval into $B+1$ parts, one per attempt and one to spare. We need at most $r+1$ divisions, and record three levels and a subset of $[r]$ as a color. Thus we take
\[
    N=(B+1)^{r+1},\qquad c=2^r(N+1)^3.
\]

Take $X_0=\{*\}$ and $q_0=c$. For $i=0,\ldots,N-1$ apply Lemma~\ref{lem:step} to $X_i,q_i$ to obtain $Y_i,q_{i+1}$, and put $X_{i+1}=X_i\times Y_i$. These sets $X_i$ form the levels of a rooted tree, with $(x,y)$ a child of $x$.

Construct the graphs in reverse order. Let $H_N$ be the graph on no vertices with coordinates $X_N$. For $i=N-1,\ldots,0$ apply the lemma to $H_{i+1}$ to obtain $H_i$ with coordinates $X_i$.

Fix any labeling $\lambda$ of $H_0$ by $[r]$ and put $F_0=\varnothing$. Applying the last part of Lemma~\ref{lem:step} at each step with the induced labeling and the tests just obtained, we get nested copies and test sets
\[
    H_0\supseteq H_1\supseteq\cdots\supseteq H_N,\qquad |F_i|\le q_i.
\]
Every test in $F_i$ restricts to a test in $F_{i+1}$. Write $\cL_i$ for $\cL_{F_i}$ in $H_i$ with the induced labeling. We fix these choices before coloring the assignments in Lemma~\ref{lem:tree}.

\medskip
\textbf{The reserve.}
Why do we need a reserve in addition to the question marks? A question mark may become definite at the very next level. We want every undecided coordinate to stay in reserve along the slices read by the tests. Fix an assignment $x$. Let $y_i(O)$ be the slice used in the chosen copy of $H_{i+1}$ for $O\in\mathcal O(H_i)$. Put $P_0(x)=X_0$ and
\begin{equation}\label{eq:reserve}
    D_i(x)=\mathrm{pr}_{Y_i} C_{i+1}(x)\cup\{y_i(O):O\in F_i\},
    \qquad P_{i+1}(x)=P_i(x)\times D_i(x),
\end{equation}
where $\mathrm{pr}_{Y_i}$ denotes projection onto $Y_i$. A question mark has a question mark at its parent, so $C_i(x)\subseteq P_i(x)$ by induction. Also $|D_i(x)|\le c+q_i\le 2q_i$.

For $i\le j$ put $A_{i,j}(x)=P_i(x)\setminus P_j(x)$, lifting $P_i(x)$ to level $j$. These are the coordinates leaving the reserve during $(i,j]$. Disjoint intervals give disjoint sets of allowed errors. Moreover, \emph{we can change a word on $A_{i,j}(x)$ without any test at level $i$ seeing the change}. Indeed, along the successive slices of a test a coordinate starting in $P_i(x)$ stays in reserve by~\eqref{eq:reserve}, and one starting outside it can never enter.

\subsection{Extending the list}\label{sec:trials}

Fix $x$. We start with the interval $(0,N]$ and the empty list. In general we have an interval $(u,h]$ and a list $A_1,\ldots,A_d$ of disjoint subsets of $X_u\setminus P_u(x)$. For $u<t\le h$, a word $T$ on $X_t$ is \emph{eligible} if it agrees with the definite bits of $x$ on the first level $u+1$ of the interval. Thus $T$ is free on $C_{u+1}(x)$.

Call $(u,h]$ \emph{successful} if for every $u<t\le h$ and eligible $T$ on $X_t$ there are distinct labels
\[
    a_j\in\cL_t(T;A_j,P_t(x)),\qquad j\in[d].
\]
We ask for every level and every eligible word because we will want to change the word and read it one level further down. The initial interval is successful. A word eligible for a subinterval is eligible for the parent interval since definite bits are inherited.

We want one failure to force labels onto the neighbors and a later one to restrict the center's label. The gap between them will let us correct the word on the neighbors without affecting the earlier tests.

Divide a successful interval $(u,h]$ into $B+1$ equal consecutive subintervals. Set aside the last one so that we can always go one level further. For each of the first $B$ subintervals $(s,s']$, try to append $A_{u,s}(x)$ to the original list. This entry lies in $P_u(x)$, so it misses all old entries, and the enlarged list avoids $P_s(x)$. In the first subinterval $s=u$, so the new entry is empty. We still need a further label, this time with no errors outside the reserve and no errors at all on tests.

If any of these subintervals is successful for its enlarged list, continue with it. Eventually all $B$ attempts fail. Indeed, after $d\le r$ extensions the length is $(B+1)^{r+1-d}$, so we can still divide, whereas $r+1$ entries would require $r+1$ distinct labels.

For each failure choose a witnessing level $t\in(s,s']$ and eligible word $T$. The old list can still be filled by success of $(u,h]$, but every filling uses every label in
\[
    \cL_t(T;A_{u,s}(x),P_t(x)),
\]
since an unused label would extend it. Since $B>2^r$, two failures give the same set $L\subseteq[r]$. Let $s$ be the left endpoint of the later of these two subintervals. Give $x$ the color $(u,s,h,L)$. In particular, we need to record neither the old list nor the witnessing words.

\subsection{Comparing the two failures}
\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:step}]
    We used at most $c$ colors. By Lemma~\ref{lem:tree} we obtain assignments $x,y$ with the same color $(u,s,h,L)$ satisfying
    \[
        C_i(y)\subseteq C_i(x)\subseteq P_{i-1}(y),\qquad P_i(y)\subseteq P_i(x),
    \]
    for $1\le i\le N$. Indeed, $C_{i-1}(y)\subseteq P_{i-1}(y)$, and $D_{i-1}(y)\subseteq D_{i-1}(x)$ by~\eqref{eq:reserve} since both assignments use the same test slices. The last inclusion now follows by induction from $P_0(y)=P_0(x)=X_0$.

    The point of finding two failures is that we can now order them. Take the earlier one for $x$, witnessed by $T$ at level $t$, and the later one for $y$, witnessed by $U$ at level $\ell$. By the choice of $s$ and the subinterval set aside,
    \begin{equation}\label{eq:later}
        u<t\le s<\ell<h,\qquad L=\cL_\ell(U;A_{u,s}(y),P_\ell(y)).
    \end{equation}
    The old lists may differ. We use only the list $A_1,\ldots,A_d$ for $x$. Every filling of it for $T,P_t(x)$ at level $t$ uses every label in $L$.

    We want a center in $H_\ell$ whose label belongs to $L$. To use Lemma~\ref{lem:step} we must supply its neighbor labels in $H_{\ell+1}$. We will fill the old list there and read the same witnessing vertices back in $H_t$, where the earlier failure forces their labels to cover $L$.

    Lift $T$ to $X_\ell$. If we request $T$ on the neighbors and $U$ at the center, the center may read $\ovl T$ off the tests. Where might this differ from $U$? Both words are eligible for the parent interval in their respective assignments. Hence by Lemma~\ref{lem:tree}, all agreements of $T,U$ lie in $C_{u+1}(x)\subseteq P_u(y)$. We have the partition
    \[
        P_u(y)=
        \underbrace{A_{u,s}(y)}_{\text{last entry for }y}
        \ \dot\cup\ \underbrace{A_{s,\ell}(y)}_{\text{missed by tests at }t}
        \ \dot\cup\ \underbrace{P_\ell(y)}_{\text{reserve for }y}.
    \]
    Off the tests,~\eqref{eq:later} allows errors on the first and last parts. Only the middle part needs a correction.

    Put $T'=\ovl U$ on $A_{s,\ell}(y)$ and $T'=T$ elsewhere on $X_\ell$. We changed $T$ only at agreements with $U$, so $T'$ is still eligible for $(u,h]$ for $x$. Lift it to $X_{\ell+1}$. Since $\ell+1\le h$, success gives distinct labels
    \begin{equation}\label{eq:transfer}
        a_j\in\cL_{\ell+1}(T';A_j,P_{\ell+1}(x))
        \subseteq\cL_t(T;A_j,P_t(x)),\qquad j\in[d].
    \end{equation}
    For the inclusion, take a vertex witnessing a label on the left. In $H_t$ we read its word along the successive slices down to $H_{\ell+1}$. Since $t\le s<\ell$, we have
    \[
        A_{s,\ell}(y)\subseteq A_{t,\ell+1}(y)\subseteq P_t(y)\subseteq P_t(x).
    \]
    Thus both the correction and $P_{\ell+1}(x)$ lie over $P_t(x)$, so we read $T$ outside $A_j\cup P_t(x)$ for every orientation. On a test the restrictions remain tests through level $\ell+1$, and the slices miss $A_{t,\ell+1}(y)$ altogether. Hence we read $T$ outside $A_j$ on tests. This proves the inclusion, so the earlier failure gives $L\subseteq\{a_1,\ldots,a_d\}$.

    Apply Lemma~\ref{lem:step} at level $\ell$ with words $T',U$, the old entries $A_j$, reserve $P_\ell(x)$ and labels $a_j$. The entries avoid $P_\ell(x)$ since they avoid $P_u(x)$. The hypothesis~\eqref{eq:hyp} holds by~\eqref{eq:transfer} with $D=D_\ell(x)$, since $P_{\ell+1}(x)=P_\ell(x)\times D_\ell(x)$. The resulting center $v$ reads $U$ on $F_\ell$ and either $U$ or $\ovl{T'}$ otherwise. By construction $\ovl{T'}$ agrees with $U$ outside $A_{u,s}(y)\cup P_\ell(y)$. Thus~\eqref{eq:later} gives
    \[
        \lambda(v)\in L\subseteq\{a_1,\ldots,a_d\}.
    \]
    In particular $d\ge 1$ and some neighbor of $v$ has label $\lambda(v)$, giving a monochromatic edge.

    We have proved $\chi(H_0)>r$. Each step preserves triangle-freeness since the centers are independent and each meets any given copy at most once. Placing the centers last at each step gives at most $r$ earlier neighbors per vertex, so $H_0$ is $r$-degenerate and greedy coloring gives $\chi(H_0)=r+1$. Choose an inclusion-minimal subgraph $H$ of chromatic number $r+1$. Thus every proper subgraph of $H$ is $r$-colorable. Its minimum degree is at least $r$, since an $r$-coloring after deleting a vertex of smaller degree would extend. Thus its minimum degree and degeneracy both equal $r$.

    Every orientation of $H$ extends to an orientation of $H_0$. Reading the unique coordinate in $X_0$ gives an acyclic two-coloring of this orientation, and hence of its restriction to $H$. Since $\chi(H)\ge3$, orienting an odd cycle cyclically gives the reverse inequality. Thus $\dichi(H)=2$. Since $r$ can be arbitrarily large, there is no $f_k$ as in Question~\ref{ques:chi_dichi} for any $k\ge3$.
\end{proof}

\section{Choosing the stars}\label{sec:incidence}

How do we choose the stars in Lemma~\ref{lem:step} before seeing the labels? We first specify what to guess. A \emph{request} is a tuple $R=(T,U,A_1,\ldots,A_d,P,a_1,\ldots,a_d)$ as in the lemma, leaving $D$ unspecified. The set $\cR$ of all requests depends only on $X$ and $r$.

Represent each copy of $K$ by a point called a \emph{row}. We construct a bipartite graph on rows and centers. On each edge we guess a request $R$, a set $D$ of slices to avoid and a labeling of the copy. Call this triple a \emph{name}.

To choose the neighbor in a copy we give the edge a small set $Q$ of tests, called a \emph{query}, and seek a witness for the corresponding label in~\eqref{eq:hyp} with $F'=Q$. An error over $P$ requires a slice in $D$ and an orientation outside $Q$. We must prevent this from happening twice at the same center, while still marking enough centers to guess correctly on all tests.

\begin{lem}\label{lem:star}
    For each integer $m\ge 1$ there exist a set $Y\ne\varnothing$ and an integer $b$ with the following property. Let $J,\mathcal N$ be nonempty sets of inputs and names, respectively, and fix $B_\nu\subseteq Y$ with $|B_\nu|\le m$ for each $\nu\in\mathcal N$.

    There is a bipartite graph on rows $W$ and centers $I$, each center of degree $m$, with the following two rules. Each edge $e$ carries a name $\nu_e\in\mathcal N$ and a query $Q_e\subseteq J$ of size at most $b$.
    \begin{enumerate}[label=\textup{(\roman*)}]
        \item Given inputs $\theta_w\in J$ for $w\in W$, the first rule chooses $y_w\in Y$ for $w\in W$ so that at each center at most one edge $e$ to a row $w$ \emph{fails}, meaning that
        \begin{equation}\label{eq:failure}
            y_w\in B_{\nu_e}\qquad\text{and}\qquad \theta_w\notin Q_e.
        \end{equation}
        \item Given an orientation, the second rule marks centers whose stars have acyclic union. For any collection of at most $m$ orientations and any $\gamma:W\to\mathcal N$, some center is marked in all these orientations and satisfies $\nu_e=\gamma(w)$ on every incident edge $e$ to a row $w$.
    \end{enumerate}
\end{lem}

The rule in \textup{(ii)} sees only its own orientation and never sees $\gamma$. We prove Lemma~\ref{lem:star} in Sections~\ref{sec:rounds}--\ref{sec:independent}.

\begin{proof}[Proof of Lemma~\ref{lem:step} assuming Lemma~\ref{lem:star}]
    \textbf{Choosing the neighbors.}
    We want some request to occur at least $r$ times at each center, even though the guesses for $D$ and the labeling may differ. Take $m=\max\{2q,r|\cR|\}$ and choose $Y,b$ by Lemma~\ref{lem:star}. Put
    \[
        \cD=\{D\subseteq Y:|D|\le 2q\},\qquad q'=q+b|\cR|\,|\cD|.
    \]
    This allows one query for each pair $(R,D)$ in addition to the original tests.

    Given $K$, take $J=\mathcal O(K)$ and all names $\nu=(R,D,\lambda)$ with $R\in\cR$, $D\in\cD$ and $\lambda:V(K)\to[r]$. Put $B_\nu=D$. In the graph of Lemma~\ref{lem:star} replace each row $w$ by a copy $K_w$ identified with $K$.

    At each center choose a request $R$ occurring on at least $r$ incident edges. Assign to each $j\in[d]$ a different one of these edges. For such an edge $e$ to $w$, with name $(R,D,\lambda)$, join the center to a vertex of $K_w$ witnessing
    \begin{equation}\label{eq:join}
        a_j\in\cL_{Q_e}(T;A_j,P\times D)
    \end{equation}
    under the guessed labeling $\lambda$, if one exists. Omit the edge otherwise, and omit unassigned edges. This defines $H$. Even if the guessed label is wrong, the vertex still satisfies both accuracy conditions in the definition of $\cL_{Q_e}$. We keep the original bipartite graph for both rules.

    \medskip
    \textbf{The acyclic colorings.}
    Given $O\in\mathcal O(H)$, use rule \textup{(i)} with $\theta_w=O|_{K_w}$ and take slice $y_w$ in $K_w$. The orientation $O$ gives directions to the retained edges of the bipartite graph. Orient the omitted edges by a fixed convention and apply rule \textup{(ii)}.

    Give a marked center word $U$ and an unmarked one word $\ovl T$ for its chosen request. At any coordinate $x$ an unmarked center has at most one neighbor of its bit. Indeed, if $x\notin P$, a neighbor assigned to $j$ can disagree with $T(x)$ only if $x\in A_j$, and these sets are disjoint. If $x\in P$, a disagreement requires $y_w\in D$ and $\theta_w\notin Q_e$, so $e$ fails. This happens at most once by \textup{(i)}.

    A monochromatic directed cycle in $O$ thus avoids the unmarked centers. It cannot lie in one copy by the choice of a common slice. Replacing each maximal segment in a copy by its row would therefore give a nonempty directed closed walk in the union of the marked stars, a contradiction.

    \medskip
    \textbf{Finding the copy.}
    Fix a labeling of $H$ and a set $F$ of at most $q$ tests. In each row $w$ start $F'_w$ with the restrictions of $F$. For each pair $(R,D)$, if some query $Q\subseteq J$ of size at most $b$ makes even one membership in~\eqref{eq:hyp} false with $F'=Q$ in $K_w$, replace $F'_w$ by $F'_w\cup Q$ for one such $Q$. Thus $|F'_w|\le q'$. Adding tests can only remove labels. Consequently, if~\eqref{eq:hyp} holds for $F'_w$, it holds for \emph{every} query of size at most $b$, possibly with different witnesses.

    For fixed labels and tests the conclusion depends only on $R$. The row and $D$ occur only in the hypothesis.

    Suppose no row works. At each row choose a pair $(R,D)$ satisfying~\eqref{eq:hyp} for $F'_w$ for which no center in $H$ has the required neighbor labels and satisfies~\eqref{eq:center}. Let $\gamma(w)$ be this pair together with the actual labeling of $K_w$. Apply \textup{(ii)} to $\gamma$ and the at most $q\le m$ orientations arising from $F$. Some center is marked on all tests and guessed every neighboring name correctly.

    Consider the request $R$ chosen at this center. Every edge assigned to a $j$ was retained, since the pair at its row satisfies~\eqref{eq:hyp} for that edge's own query. Since the labelings were guessed correctly, the center has exactly the required neighbor labels. It reads $U$ on $F$ and either $U$ or $\ovl T$ elsewhere. This contradicts the choice of any of the at least $r$ rows that proposed $R$, even if $d=0$.
\end{proof}

\section{Marking centers in successive rounds}\label{sec:rounds}

First allow the marking rule in Lemma~\ref{lem:star} to remember earlier orientations. In each of $m$ rounds we are given an orientation and must immediately mark centers whose stars have acyclic union. After the last round, for every naming of the rows, some center marked in every round must have guessed all its neighbors' names correctly. Rule \textup{(i)} is unchanged.

We increase the center degrees one at a time. For the guesses alone, add a new row and take a copy of the old graph for each name it could receive. Join the new row to all centers of this copy, guessing that name on every new edge. In one copy all new guesses are correct, and there we can use the old guarantee.

\medskip
\textbf{Avoiding directed cycles.}
A cycle could leave the new row through one center and return through another. We use many new rows in a common order, arranging that every entrance into a copy precedes every exit.

Consider one round. In each copy keep the old rows and make many groups of centers, each containing one duplicate of each old center with all its old edges. Give the duplicates distinct new neighbors, ordered by group. Two groups must agree on all corresponding edge directions, old and new, if there are enough groups.

\begin{samepage}
For each old center retain the earlier duplicate if the new edge enters the copy and the later one if it leaves. This orders the entrances before the exits and induces one orientation of the old graph (see Figure~\ref{fig:copies}).\par
\end{samepage}

\begin{figure}[H]
    \myfloatalign
    \begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,line width=.65pt]
        \node[fill=black,inner sep=0pt,circle,minimum size=2.8mm] (old) at (6,1.8){};
        \node[above=1pt] at (old.north){old row};
        \foreach \x/\n/\lbl in {1/a/1,3.8/b/2,8.2/c/1,11/d/2}{
            \node[draw,circle,inner sep=0pt,minimum size=6.1mm] (\n) at (\x,.33){$s_{\lbl}$};
            \node[fill=black,circle,inner sep=0pt,minimum size=2.8mm] (r\n) at (\x,-.85){};
        }
        \draw[->,semithick] (ra)--(a);
        \draw[->,semithick] (d)--(rd);
        \draw[->,densely dashed] (b)--(rb);
        \draw[->,densely dashed] (rc)--(c);
        \draw[->,semithick] (a)--(old);
        \draw[->,semithick] (old)--(d);
        \draw[->,densely dashed] (c)--(old);
        \draw[->,densely dashed] (old)--(b);
        \draw[->] (.35,-1.23)--(11.65,-1.23);
        \node at (2.4,-1.57){first group};
        \node at (9.6,-1.57){second group};
        \node at (6,-1.57){order of the new rows};
    \end{tikzpicture}
    \caption{Two groups with the same directions. The solid edges are retained. The path through the old row goes from the first group to the second.}
    \label{fig:copies}
\end{figure}

What if the path in Figure~\ref{fig:copies} is reversed in the next round? We give the new rows one order per round. In the first order we need two groups, one entirely before the other. Give each group the same set of positions. In every later order, if position $u$ precedes position $v$, \emph{both} copies of $u$ should precede \emph{both} copies of $v$. Then we are free to choose a different group for each center.

\medskip
\textbf{Preventing two failures.}
Why should the value $y_w$ depend on inputs at other rows? For $m\ge 2$, include a name forbidding just $y$ for each $y\in Y$ and take $|J|>b|Y|$. If $y_w$ depended only on $\theta_w$, some value at each row would be attained by more than $b$ inputs. Give the row the name forbidding that value. At a center guessing all these names correctly we could choose each neighboring input outside its query to give the forbidden value. All $m$ edges would fail.

We take $Y=\Sigma\times Z^m$ and write $y_w=(\sigma_w,z_{w,1},\ldots,z_{w,m})$. At step $i$ we assign $\sigma_w$ to each new row using the inputs on all new rows. In each copy we put the same $z$ in position $z_{w,i}$ of every old row $w$. Whenever a new edge can fail, we want $z$ to rule out failures on all old edges at its center.

Index the duplicates in a copy by $L$. For $\lambda\in L$ let $A_\lambda$ be the union of the projections of the forbidden sets on its old edges onto the $i$-th copy of $Z$. Thus $|A_\lambda|\le(i-1)m\le m^2$. If we guess name $\nu$ for a new row $w$, let $C_w$ be the projection of $B_\nu$ onto $\Sigma$. A new edge to $w$ can fail only if $\sigma_w\in C_w$ and $\theta_w$ is outside its query. The next lemma leaves us a choice of $z$ outside all the corresponding sets $A_\lambda$.

\setlength{\parskip}{\medskipamount}
\begin{lem}\label{lem:select}
    For each integer $m\ge 1$ there exist nonempty sets $\Sigma,Z$ and an integer $b$ as follows.

    Let $L,J$ be nonempty sets, with $m$ linear orders on $L$, and let $A_\lambda\subseteq Z$ have size at most $m^2$ for $\lambda\in L$. There is a set $W$ with $m$ linear orders and a map $\sigma:J^W\to\Sigma^W$ with the following property.

    Given any sets $C_w\subseteq\Sigma$ of size at most $m$ for $w\in W$, we can choose distinct rows $w_\lambda$ in $W$ preserving all $m$ orders on $L$, and sets $Q_\lambda\subseteq J$ of size at most $b$, so that for every $\theta\in J^W$,
    \begin{equation}\label{eq:spare}
        \bigcup_{\substack{\lambda\in L:\ \sigma_{w_\lambda}(\theta)\in C_{w_\lambda}\\
                                      \theta_{w_\lambda}\notin Q_\lambda}} A_\lambda
        \ne Z.
    \end{equation}
\end{lem}

Here $\sigma_w(\theta)$ denotes entry $w$ of $\sigma(\theta)$. The copies share $W$ and $\sigma$, but each chooses its own neighbors and queries according to its guesses, before seeing $\theta$. We prove Lemma~\ref{lem:select} in Section~\ref{sec:rows}.

\subsection{Preserving several orders}\label{sec:prefix}

We will use the same observation twice, first to duplicate centers and then to choose rows. Give a finite nonempty alphabet $L$ several linear orders and order the words of length $R$ lexicographically in each of them. If for every $\lambda\in L$ we choose a word starting with $P\lambda$, where $P$ is a common prefix, the chosen words form a copy of $L$ in all the orders.

Suppose the words have been colored with $C$ colors. Call a prefix $P$ of length less than $R$ \emph{good} if some color occurs under every $P\lambda$, $\lambda\in L$. Then we can choose our copy monochromatically. For $R\ge C$ there is always a good prefix. Indeed, if $P$ is not good, some color occurring under $P$ disappears under some $P\lambda$. Starting with the empty prefix, we can lose a color at most $C-1$ times.

\subsection{The construction for successive rounds}\label{sec:successive}

\begin{proof}[Proof of Lemma~\ref{lem:star} for successive rounds]
    Take $\Sigma,Z,b$ from Lemma~\ref{lem:select} and $Y=\Sigma\times Z^m$. Given $J,\mathcal N$ and the forbidden sets, induct on the degree $i$ of each center, keeping $m$ rounds. At step $i$ rule \textup{(i)} uses $\Sigma\times Z^i$ and the projections of $B_\nu$ onto these coordinates. For $i=0$ take one isolated center and mark it in every round.

    Suppose the old centers $I$ have degree $i-1$. We will place one duplicate of each $s\in I$ at each of a number of positions. Since each duplicate will have degree $i$, the directions of the edges at a position give at most $C=2^{i|I|}$ patterns.

    \medskip
    \textbf{The positions.}
    Let $S_0$ consist of one point. For $p=1,\ldots,m$ put
    \[
        T_p=\{0,1\}\times S_{p-1},\qquad S_p=T_p^C.
    \]
    Give $T_p$ a first order putting the whole first half before the second. Its remaining $p-1$ orders compare the $S_{p-1}$ entries first, using their respective orders. Break ties arbitrarily. Give $S_p$ the corresponding lexicographic orders. By Section~\ref{sec:prefix}, any $C$-coloring of $S_p$ gives a monochromatic copy of $T_p$ preserving all $p$ orders.

    \medskip
    \textbf{Adding the edges.}
    Give $L=I\times S_m$ the $m$ orders comparing the position in $S_m$ first. For $\lambda=(s,u)$ let $A_\lambda$ be the union, over all old edges $e$ at $s$, of the projections of $B_{\nu_e}$ onto the $i$-th copy of $Z$. Apply Lemma~\ref{lem:select} to obtain the new rows $W$, their orders and $\sigma$.

    For each map $\gamma:W\to\mathcal N$ take a separate copy of the old rows. In this copy replace each $s\in I$ by its duplicates $(s,u)$ with all old edges, guesses and queries. Let $C_w$ be the projection of $B_{\gamma(w)}$ onto $\Sigma$. Use Lemma~\ref{lem:select} with these sets and join each duplicate $\lambda$ to $w_\lambda$, guessing $\gamma(w_\lambda)$ with query $Q_\lambda$.

    \medskip
    \textbf{Choosing the values.}
    Apply $\sigma$ to the inputs on $W$ for their first coordinates and fill their remaining coordinates arbitrarily. In each copy apply the old rule to the old rows and append to all their values the same $z$ outside the union in~\eqref{eq:spare} for that copy. Appending a coordinate can only remove old failures. If the new edge at $\lambda$ fails, then $\lambda$ contributes to the union. Hence $z\notin A_\lambda$, ruling out failures on all old edges at $\lambda$.

    \medskip
    \textbf{Marking the centers.}
    In round $j$, let $p=m-j+1$ be the number of rounds left, including the present one. In each copy we have one surviving duplicate of each $s\in I$ at each position of $S_p$. In the remaining $p$ orders on $W$, the new neighbors at distinct positions occur in the prescribed orders of $S_p$, regardless of the centers. This holds initially by the choice of the rows $w_\lambda$.

    In each copy color the positions by their direction patterns and find a monochromatic copy of $T_p$. For each $s$ and each $u\in S_{p-1}$ retain the duplicate at $(0,u)$ if its new edge enters the copy and the one at $(1,u)$ if it leaves. This is well defined since the patterns agree. Discard the rest. The last $p-1$ orders compare $u$ first, so the retained duplicates satisfy the same condition with positions $S_{p-1}$.

    All retained duplicates of $s$ agree on their old edge directions. This gives one orientation of the old graph. Play the next round of its strategy and mark exactly the retained duplicates of the centers it marks. All retained duplicates, including unmarked ones, survive to the next round.

    A directed cycle of marked stars avoiding $W$ would project to a nonempty directed closed walk of old marked stars in one copy. Between consecutive visits to $W$, a cycle meeting $W$ would enter a copy in the first half and leave in the second. Since $\lambda\mapsto w_\lambda$ preserves the $j$-th order, each passage moves strictly forward in the same order on $W$. Both cases are impossible.

    Finally, given a naming of all rows, take the copy indexed by its restriction to $W$. All new guesses there are correct. By induction some old center $s$ guessed correctly and was marked in every round. Its final surviving duplicate was retained and marked in every round and has all guesses correct.
\end{proof}

\section{Choosing the new rows}\label{sec:rows}

To prove Lemma~\ref{lem:select}, put $h=m^2$ and let $Z$ be the disjoint union of $h+1$ boxes $Z_1,\ldots,Z_{h+1}$ of size $mh^2+1$ each. Every $A_\lambda$ misses at least one box. Assign $\lambda$ to the first such box, writing $L_i$ for the indices assigned to $Z_i$.

Given $\theta$, call $\lambda$ \emph{bad} if it contributes to the union in~\eqref{eq:spare}. Consider the first box $Z_i$ with a bad index. All the sets assigned to it miss $Z_i$ entirely. Hence it suffices to arrange that in every \emph{later} box the bad indices give at most $m$ distinct sets $A_\lambda$. Indeed, at most $h$ later boxes can then cover at most $h\cdot m\cdot h$ points of $Z_i$, leaving one point free.

How can we limit the number of such sets? Take $\Sigma=2^Z$, so each $A_\lambda$ is itself a letter. Call $C_w$ the \emph{type} of $w$. Suppose the selected rows in a box all have type $C$ and read $\sigma_{w_\lambda}(\theta)=\pi(A_\lambda)$ for some permutation $\pi$ of $\Sigma$. Each bad index then has $A_\lambda\in\pi^{-1}(C)$, giving the desired bound of $m$. The following consequence of Lemma~\ref{lem:signs} gives us permutations with a few exceptions.

\begin{cor}\label{cor:words}
    Suppose $|\Sigma|=d$ is a power of two. In any $c$-coloring of the words $f:S\to\Sigma$ there are $d$ words of the same color whose values exhaust $\Sigma$ at every position with at most $(d-1)(c-1)$ exceptions. The words may repeat.
\end{cor}

\begin{proof}
    For $d=1$ this is immediate and for $d=2$ it follows from the binary case proved after Lemma~\ref{lem:signs}. Write a letter as a bit followed by a letter from an alphabet of size $d/2$. For each first-bit word, apply induction to the remaining letters and color the first-bit word by the common color of the resulting $d/2$ words. Choose two first-bit words of the same color agreeing in at most $c-1$ positions. Their two families together give all letters wherever the bits differ and neither family has an exception. This leaves at most $(c-1)+2(d/2-1)(c-1)=(d-1)(c-1)$ exceptions.
\end{proof}

To deal with the exceptions we work from left to right. In each box the positions in Corollary~\ref{cor:words} will be the possible inputs on the rows chosen for earlier boxes. We put the entries of each exceptional input into the queries on those earlier rows. Thus an exception can occur only if no earlier index is bad.

\begin{proof}[Proof of Lemma~\ref{lem:select}]
    Let $u$ count the possible types, put $e=(|\Sigma|-1)(u-1)$ and take $b=he$. Set $t=|L|$, let $F$ count the functions $J^t\to\Sigma$ and take an integer $R>(h+1)uFt$.

    We must define $\sigma$ before knowing which rows will be chosen, so we use functions of the inputs on \emph{all} earlier rows. For box $Z_i$ let $W_{<i}$ consist of all rows in preceding boxes. For each function $g:J^{W_{<i}}\to\Sigma$ make a group of rows, one at each address in $L^R$. Every row $w$ in this group receives the value
    \[
        \sigma_w(\theta)=g(\theta|_{W_{<i}}).
    \]
    In the first box the functions are constants. This defines $W$ and $\sigma$. For each of the $m$ orders on $L$, order $W$ lexicographically by address, breaking ties arbitrarily.

    Given the types $C_w$, use them to color the addresses within each group. We seek a prefix as in Section~\ref{sec:prefix} which is good in almost every group. For a prefix $P$ count the types under $P$ in each group, average within each box and add these $h+1$ averages. The sum starts at most $(h+1)u$ and never increases. If $P$ is bad in at least a $1/F$ fraction of the groups in some box, each of these groups loses a type under some extension $P\lambda$. One of the $t$ choices of $\lambda$ thus decreases the sum by at least $1/(Ft)$. We cannot make $R$ such extensions. Thus we can fix a prefix $P$ of length less than $R$ which is bad in strictly fewer than a $1/F$ fraction of the groups in each box.

    Process the boxes in order. In box $Z_i$ let $E$ consist of the previously selected rows. The groups indexed by functions of $\theta|_E$ alone might all be bad. We therefore translate these functions by a common summand, using symmetric difference as addition on $\Sigma$.

    Choose $g:J^{W_{<i}}\to\Sigma$ uniformly at random. For each fixed $f:J^E\to\Sigma$ the group indexed by
    \[
        \omega\longmapsto g(\omega)+f(\omega|_E)
    \]
    is uniform, so the probability that $P$ is not good in this group is less than $1/F$. As $|E|\le t$, there are at most $F$ choices of $f$. Thus we can fix $g$ for which $P$ is good in all these groups.

    Color each $f$ by a type occurring under every $P\lambda$ in its translated group. By Corollary~\ref{cor:words} there are functions $f_A$, $A\in\Sigma$, of one color $C$ whose values exhaust $\Sigma$ except on a set of at most $e$ tuples in $J^E$. For each such tuple $\eta$ insert $\eta_{w_\lambda}$ into the query $Q_\lambda$ of every earlier index $\lambda$. Each query starts empty and receives at most $e$ entries from each of at most $h$ later boxes, so $|Q_\lambda|\le b$.

    For $\lambda\in L_i$ choose $w_\lambda$ of type $C$ under $P\lambda$ in the translated group for $f_{A_\lambda}$. The prefixes ensure that the rows are distinct and preserve all orders, even across boxes. Whenever $\theta|_E$ is not exceptional,
    \[
        A\longmapsto g(\theta|_{W_{<i}})+f_A(\theta|_E)
    \]
    is a permutation of $\Sigma$, and its value at $A_\lambda$ is $\sigma_{w_\lambda}(\theta)$. This completes the choice for $Z_i$.

    If $\lambda$ is bad, then $\theta_{w_\lambda}\notin Q_\lambda$, so no later box sees an exceptional tuple. The count at the start of this section now gives~\eqref{eq:spare}.
\end{proof}

\section{Marking the centers independently}\label{sec:independent}

We must now mark centers knowing only the current orientation. Take disjoint copies of the graph from Section~\ref{sec:successive}. An orientation of their union is a word, one letter per copy. At each position we simulate a play ending in the actual letter and use only the last marks. It suffices that, for some copy, the plays simulated for the different orientations are all initial segments of one play.

Consider two rounds. Predict a letter $a$ and simulate the first round with $a$. If the prediction is correct, stop. Otherwise play the actual letter $b$ in the second round. If two predictions agree and at least one is correct, the plays are either both $a$, or $a$ and $ab$. In either case one is a prefix of the other. We extend this idea by predicting whole blocks at once.

\begin{lem}\label{lem:prediction}
    Let $\Gamma$ be a nonempty finite alphabet and $q\ge 1$ an integer. For some $n\ge 1$ there is a rule assigning to each $x\in\Gamma^n$ at each position $j$ a word $s_j(x)$ of length between $1$ and $q$ ending in $x_j$. For any $q$ inputs there is a position $j$ where the $q$ assigned words are linearly ordered by the prefix relation.
\end{lem}

\begin{proof}
    For $q=1$ take $n=1$ and the word itself. Suppose $d$ works for $q-1$, and put $A=\Gamma^d$.

    \begin{claim}\label{cl:predict}
        For some $N$ there is a map $\rho:A^N\to A^N$ such that for any $q$ words, at some position their predictions agree and at least one prediction is correct.
    \end{claim}

    \begin{claimproof}
        Index the positions by all functions $f:V\to A$ on a finite set $V$ to be chosen. We will associate a vertex $v_x\in V$ to each word $x$ and predict $\rho(x)_f=f(v_x)$.

        Call $U\subseteq V$ with $1\le |U|\le q$ bad for $x$ if no $f$ is constant on $U$ with value $x_f$. There cannot be $|A|$ disjoint bad sets for $x$. Indeed, prescribe a different constant on each of them and extend to a function $f$. One of these constants must be $x_f$. Hence the union $H_x$ of a maximal disjoint family of bad sets meets every bad set and has size at most $a=q|A|$.

        Suppose we have a digraph on $V$ in which every set of size at most $a$ has a common predecessor and there is no directed cycle of length at most $q$. Choose $v_x$ to be a common predecessor of $H_x$. Given $q$ words, let $U$ consist of their chosen vertices. If $U$ were bad for every word $x$ in the list, each $v_x$ would have an out-neighbor in $U\cap H_x$. Following these edges gives a cycle of length at most $|U|\le q$. Thus some word admits the required $f$.

        Such a digraph exists by Anbalagan et al.~\cite[Theorem~11]{Anbalagan}. Our proof is a variant of the tree arguments of L\'echine and Seiller~\cite[Definition~5.3 and Lemma~3]{LS} and Lockhart~\cite[Lemma~2.4]{ML}. We keep only the set of symbols on each level. Excluding the root symbol from all later levels forbids short returns.

        Take a ground set of size $1+a+\cdots+a^q$ and let $V$ consist of tuples $S=(S_0,\ldots,S_q)$ of its subsets with
        \[
            |S_0|=1,\qquad |S_i|\le a^i\ (1\le i\le q),\qquad S_0\cap(S_1\cup\cdots\cup S_q)=\varnothing.
        \]
        Put $S\to T$ if $T_i\subseteq S_{i+1}$ for $0\le i<q$. For a collection $\mathcal T$ of at most $a$ vertices, let $S_{i+1}=\bigcup_{T\in\mathcal T}T_i$. Then $|S_{i+1}|\le a^{i+1}$, leaving an element for $S_0$ and giving a common predecessor. A directed walk from $S$ back to $S$ of length $1\le j\le q$ would give $S_0\subseteq S_j$, a contradiction.
    \end{claimproof}

    Take $n=Nd$ and use $\rho$ to predict the $N$ blocks of length $d$. In each correctly predicted block use the single actual letter at every position. In any other block apply the inductive rule to the actual block and prepend to each resulting word the predicted letter at its position. Thus the last letter is always the actual one and the length is at most $q$.

    For $q$ inputs, take a block with common prediction correct for at least one. At most $q-1$ inputs remain. By induction their shorter words are ordered by prefix at some position, repeating inputs if necessary and taking any position if none remain. Prepending the common letter preserves this order and gives each of these words the one-letter word as a prefix.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:star}]
    Apply Lemma~\ref{lem:prediction} with $q=m$ and $\Gamma$ the orientations of the graph from Section~\ref{sec:successive}. Take $n$ disjoint copies, using rule \textup{(i)} separately in each. For an orientation $x$ of their union, simulate the successive strategy on $s_j(x)$ in copy $j$ and use its last marks. Their stars have acyclic union since the last orientation is $x_j$.

    Given $m$ orientations, take a copy with all simulated plays ordered by prefix. Extend the longest play arbitrarily to $m$ rounds. For any naming of the rows, some center guessed correctly and was marked in every round of this play. The strategy makes the same choices on identical initial segments, so this center was marked at the end of every simulated play in the copy. Fewer orientations are handled by repetition, and the empty case by taking any orientation.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

We began with Zykov's construction, chose only some of the stars at each step and finally passed to a critical subgraph. The resulting graph $H$ still occurs as an induced subgraph of a member of Zykov's sequence. By the characterization of Marin, Thomass\'e, Trotignon and Watrigant~\cite[Theorem~1]{MTTW}, it suffices to find in every nonempty induced subgraph $G$ of $H$ a nonempty independent set $S$ such that each vertex of $S$ has at most one neighbor in each component of $G-S$.

Take a component $C$ of $G$. Since $C\subseteq H_0$ and $H_N$ is empty, there is a largest $i<N$ such that $C$ lies in a copy of $H_i$. Let $S$ consist of the centers of this copy that lie in $C$. Then $S$ is independent. If $S$ were empty, the connected graph $C$ would lie in one copy of $H_{i+1}$, contrary to the choice of $i$. Each component of $C-S$ lies in one such copy, where each center has at most one neighbor by Lemma~\ref{lem:step}.

The same restriction on the neighbors of a center makes $H$ triangle-free. Consequently, allowing cliques as color classes saves no colors in $H$. To see this, recall that the \emph{cochromatic number} $\zeta(G)$ is the least number of parts in a partition of $V(G)$ into cliques and independent sets. As Lesniak-Foster and Straight~\cite{LFS} observed, $\zeta(G)=\chi(G)$ for every triangle-free graph $G\not\cong K_2$.

Indeed, take such a partition into $\zeta(G)$ parts. If a part is not independent, it consists of the ends of an edge $uv$. Since $G\not\cong K_2$, there is another part $A$. If $A$ is independent, a two-coloring of $uv$ extends to $A$ since no vertex of $A$ sees both $u$ and $v$. Otherwise $A$ is another edge, and a triangle-free graph on four vertices is bipartite. Thus we can replace the two parts by two independent sets. Repeating this gives a proper coloring with $\zeta(G)$ colors.

Erd\H{o}s and Gimbel~\cite{EG} asked whether a graph of large cochromatic number must contain a subgraph of large dichromatic number (see also Bloom~\cite{Bloom}). The answer is negative. Every orientation of a subgraph $F$ of $H$ extends to an orientation of $H$. The two acyclic color classes of the extension remain acyclic when restricted to $F$. Thus for every $r\ge2$ the graph $H$ in Theorem~\ref{thm:main} satisfies
\[
    \zeta(H)=\chi(H)=r+1
    \qquad\text{and}\qquad
    \dichi(F)\le 2\quad\text{for every }F\subseteq H.
\]

\subsection*{Statement on the use of AI}
Over the course of multiple exchanges with the contributors, ChatGPT~6.3 Astra developed the construction and the proposed proof, and wrote almost the entire manuscript. 
We are still working to fully understand and digest the argument. 
We intend to provide a more accessible human-written version in a subsequent paper.

\begin{appendices}
\section{The octahedral Tucker lemma}\label{sec:tucker}

We give the alternating chain argument of Ky Fan~\cite{Fan} in the special case needed in Lemma~\ref{lem:signs}.

\begin{lem*}
    Label each string of length $n$ over $\{+,-,*\}$ other than the all-blank string by an element of $\{\pm1,\ldots,\pm(n-1)\}$, with opposite strings receiving opposite labels. Then two comparable strings receive opposite labels.
\end{lem*}

\begin{proof}
    Suppose otherwise. On any chain, labels with the same absolute value have the same sign. Call a chain \emph{alternating} if, on sorting its labels by absolute value, their signs alternate.

    For $1\le j\le n$, start with all positions blank and fill the first $j$ positions in any order, one at a time, giving position $j$ the sign $+$ and choosing all other signs freely. The $j$ strings obtained after the successive steps form a chain. We claim that an odd number of these chains are alternating. This is clear for $j=1$.

    For $j\ge2$ count, modulo two, the ways to delete one member of such a chain so as to obtain an alternating chain starting positively in the label order. An alternating chain contributes once, by deleting the first or the last label. A nonalternating chain contributes zero or twice. Indeed, if one deletion makes the signs alternate, the original sequence has just one consecutive equal pair and deleting either member gives the same sign sequence.

    Now count by the chain left after deletion. If an intermediate step is missing, there are two completions, since two positions can be filled in either order. This includes a missing first step. If the last step is missing, there are two choices of sign unless the unfilled position is $j$ itself. In this last case there is just one completion.

    The exceptions are therefore the alternating chains on the first $j-1$ positions starting positively in the label order, with no restriction on the sign at position $j-1$. The alternating chains on these positions come in antipodal pairs. In each pair one starts positively in the label order and one assigns $+$ to position $j-1$. Hence the number of exceptions is odd by induction. This proves the claim.

    For $j=n$ an alternating chain would require $n$ distinct absolute labels, a contradiction.
\end{proof}
\end{appendices}

\begingroup
\setlength{\parskip}{0pt}

\endgroup

\end{document}